\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A tight lower bound for Shellsort networks},
 pdfauthor={Obinna Okechukwu},
 pdfsubject={Matching size and depth bounds for Shellsort networks with arbitrary gap order},
 pdfkeywords={Shellsort, sorting networks, lower bounds, inversions, Pratt increments}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\inv}{inv}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title{A tight lower bound for Shellsort networks}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A Shellsort network compares keys at one fixed distance per pass.
If each pass must sort its residue classes on every input reaching it,
can a choice of distances improve on Pratt's 1971 network? We show that on $n$ keys, sorting all inputs in
this model takes
$\Omega(n\log^2 n)$ comparators and depth $\Omega(\log^2 n)$,
even when the gaps repeat or occur in arbitrary order. This matches Pratt's construction. The previous
size lower bounds fell short by a factor of $\log\log n$ for decreasing
gaps and $(\log\log n)^2$ for arbitrary gaps. More generally, producing order at gap
$b$, for $1\le b\le n/2$, has optimal size $\Theta(n\log^2(n/b))$
and depth $\Theta(\log^2(n/b))$. Any such network that sorts all inputs with
$O(n\log^2 n)$ comparators needs $\Omega(\log^2 n)$ distinct gaps.

For each pass we count the most inversions it can face on an input
already ordered at all earlier gaps. Winding the positions around a
circle gives each pass an interval of circumferences on which it
can first separate two winding rates. Packing intervals on products
of circles and integrating over the circumference bounds the sum of
these separate worst cases. They need not occur on the same input,
so the bound does not determine the worst running time of adaptive
Shellsort.
\end{abstract}
\medskip


\section{Introduction}

Pratt showed in 1971 that a fixed sequence of single-gap passes can
sort $n$ keys using $O(n\log^2 n)$ comparators in depth
$O(\log^2 n)$ \cite{Pratt}. Can either bound be improved if the
gaps and the comparators within each pass can be chosen freely?
For passes that completely sort their chains, we prove matching
lower bounds. In particular, a nonmonotone ordering of the gaps
cannot improve either order of growth.

Here is the model. Positions are $0,\ldots,n-1$, where $n\ge2$.
An array $A$ is \emph{$h$-ordered} if $A_i\le A_{i+h}$ whenever
$i+h<n$. Its \emph{$h$-chains} are the subsequences of positions
in each residue class modulo $h$, in increasing order. In a network
with gap list $H=(h_1,\ldots,h_m)$, every comparator in pass $j$
compares positions $(i,i+h_j)$, putting the smaller key on the
left. The list, the comparators and their layers are fixed independently
of the input. Each pass must leave its output $h_j$-ordered on every
input \emph{reaching that pass}; it need not sort an arbitrary array
presented there in isolation. All gaps are integers between $1$ and
$n-1$. Size counts comparators. Depth is the sum, over the passes,
of the numbers of layers of pairwise disjoint comparators. The keys
belong to a totally ordered set; permutations suffice for our lower
bounds. We use natural logarithms.
We call these \emph{complete-pass networks}, the Shellsort networks
studied by Cypher \cite{Cypher} and Plaxton and Suel \cite{PS}.

Order at a single gap $b$ asks for the same sort within each
$b$-chain, without asking for the chains to be interleaved in order.
The sorting question is its case $b=1$.

\begin{theorem}\label{th:optimal}
For $1\le b\le n/2$, the minimum size of a complete-pass network
that produces $b$-order on every input is $\Theta(n\log^2(n/b))$.
Its minimum depth is $\Theta(\log^2(n/b))$. The constants are
absolute, and one network attains both upper bounds.
\end{theorem}

The lower bound follows from Theorem~\ref{th:main} in
Section~\ref{sec:pass-cost}; both bounds are proved in Section~\ref{sec:pratt}.

Cypher \cite{Cypher} proved a size lower bound of order
$n\log^2 n/\log\log n$ for decreasing gaps. For arbitrary gap order
Plaxton and Suel \cite{PS} proved a bound of order
$n\log^2 n/(\log\log n)^2$; see also the earlier conference paper
\cite{PPS} and Poonen's treatment of Shellsort-type algorithms
\cite{Poonen}. Sedgewick \cite[\S3, p.~6]{Survey} attributes to Poonen the conjecture
that Pratt's networks are optimal. Poonen's published conjecture
about the worst-case comparison count of adaptive Shellsort
\cite[\S11]{Poonen} is a separate question. Theorem~\ref{th:optimal}
removes the iterated-logarithm losses for complete passes. Poonen's
more general model allows passes to end before their chains are
sorted \cite[\S2]{Poonen}. The theorem does not cover those networks.
Without a gap restriction, Batcher's merges give depth
$O(\log^2 n)$ \cite{Batcher}, and the networks of Ajtai, Koml\'os
and Szemer\'edi have depth $O(\log n)$ and size $O(n\log n)$
\cite{AKS}; see Knuth \cite[\S\S5.2.1, 5.3.4]{Knuth} for both
Shellsort and sorting networks.

Shell's original algorithm \cite{Shell} uses insertion sort within
each chain. For an input-dependent comparison schedule, the choice
of gaps and the number of comparisons have been studied separately.
Sedgewick's $O(n^{4/3})$ sequence \cite{Sedgewick} has a matching
lower bound by Weiss and Sedgewick \cite{Weiss}; Incerpi and
Sedgewick \cite{Incerpi} obtained smaller upper bounds with short
sequences. The mean on a uniform permutation is a different quantity
\cite{JLV}: the recent preprint of Du and Wan \cite{DW} gives
$O(n\log n)$ expected comparisons for suitable fixed gaps. A fixed
gap list does not make an insertion sort a fixed comparison network.

Our lower bound is an inequality for \emph{any} ordered list of gaps,
whether or not it is used for sorting. If a winding around a circle
contracts all earlier gaps, perturbing the keys by their circular
distances preserves those orders. The first gap that does not contract
then has many inversions. The cost of that particular pass limits the
circumferences at which this can happen. At every circumference the
resulting intervals separate a whole family of windings, and the
volume they occupy gives a product inequality. Integrating its
logarithm gives the square in Theorem~\ref{th:optimal}.

There are precedents for both aspects of the construction. Zang
\cite{Zang} bounds the cost of nearly geometric gap schedules;
Zhao and Ni \cite{ZN} use earlier-gap representations to bound the
work of individual passes and prove a Fourier prefix bound for
decreasing schedules without a product-grid restriction. Long \cite[Lemma~3]{Long} uses a sinusoidal perturbation to
obtain a product inequality for a decreasing gap list. Its scale
cutoff is shared by all gaps and depends on the worst total
comparison count. Here each cutoff depends only on the inversions
at its own pass. We prove the resulting inequality directly.

\section{The cost of a pass}\label{sec:pass-cost}

For a permutation $A$ of $n$ distinct keys, put
\[
 \inv_h(A)=\#\{(i,k):\, i\ge0,\ k\ge1,\ i+kh<n,\ A_i>A_{i+kh}\},
\]
with $i,k$ integers. These are all inversions within the $h$-chains,
not just adjacent descents. For a nonempty list $H=(h_1,\ldots,h_m)$,
set $g=\min_j h_j$ and let
\[
 W_j=\max\{\inv_{h_j}(A): A\text{ is }h_\ell\text{-ordered for every }
                                     \ell<j\}.
\]
The identity permutation satisfies every prefix condition.

\begin{theorem}[Inversion bound]\label{th:main}
For any such list with $2g\le n$,
\begin{equation}\label{eq:main}
 \log^2(n/g)-\log^2 2
 \ \le\ \sum_{j=1}^m\!\left\{\log^2\!\left(2+\frac{256W_j}{n}\right)
                              -\log^2 2\right\}
 \ \le\ \frac{256}{n}\sum_{j=1}^m W_j .
\end{equation}
\end{theorem}

To see why these maxima measure the cost of a network, feed it a
permutation attaining $W_j$. Every earlier comparator compares an
ordered pair, so this very permutation reaches pass $j$. An
$h_j$-comparator swaps neighbors in a single chain or leaves them
alone. A swap removes precisely their mutual inversion and changes
no other pair's relative order in that chain. Completeness requires
all $W_j$ inversions to be gone at the end of the pass. Thus, writing
$S$ and $\mathrm{dep}$ for size and depth, we have
\begin{equation}\label{eq:resource}
              S\ge\sum_j W_j,\qquad
              \mathrm{dep}\ge \frac{2}{n}\sum_j W_j .
\end{equation}
For the second inequality each layer of pass $j$ can carry at most
$\lfloor n/2\rfloor$ of its required comparators. Each summand in
\eqref{eq:resource} may have a different witness.

\section{The first gap expanded on a circle}\label{sec:local}

Write $D_q(u)=\min_{\ell\in\Z}|u-\ell q|$ for distance to zero
on the circle $\R/q\Z$, where $q>0$. The winding $i\mapsto ai\bmod q$
sends a step of length $h$ to one of circular length $D_q(ah)$.
The distance to a fixed point is $1$-Lipschitz in this metric.
It therefore provides precisely the perturbation we need: earlier
steps of length $b$ with $D_q(ab)<b$ keep their order.

\begin{lemma}\label{lem:wave}
Let $U$ be uniform on $\R/q\Z$. For $0<z\le D_q(t)$,
\begin{equation}\label{eq:wave}
       \Pr\{D_q(U+t)-D_q(U)\ge z\}=\frac12-\frac{z}{q}.
\end{equation}
\end{lemma}
\begin{proof}
Put $d=D_q(t)$. Periodicity and reflection allow us to replace
$t$ by $d\in(0,q/2]$. On $[-q/2,-d]$ the difference is $-d$; it
then rises as $2U+d$ on $[-d,0]$, equals $d$ on $[0,q/2-d]$,
and falls as $q-d-2U$ on $[q/2-d,q/2]$. Its superlevel set at
height $z$ is $[(z-d)/2,(q-d-z)/2]$, of length $q/2-z$.
This also gives the plateau length when $z=d$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.59cm,y=.29cm,font=\small,>=Stealth]
 \fill[black!10] (-1,2)--(0,4)--(2,4)--(3,2)--cycle;
 \draw[black!55,->] (-6.45,0)--(6.75,0) node[right] {$u$};
 \draw[black!55,->] (0,-4.7)--(0,5.4);
 \draw[dashed] (-6,2)--(6,2) node[right] {$z$};
 \draw[very thick,line join=round] (-6,-4)--(-4,-4)--(0,4)--(2,4)--(6,-4);
 \draw[densely dotted] (-1,2)--(-1,6.3) (3,2)--(3,6.3);
 \draw[<->] (-1,5.6)--node[above,fill=white,inner sep=1pt] {$q/2-z$} (3,5.6);
 \node[below] at (-6,0) {$-q/2$};
 \node[below] at (6,0) {$q/2$};
\end{tikzpicture}
\caption{The distance increment $D_q(u+d)-D_q(u)$ for $q=12$, $d=4$
and threshold $z=2$. The superlevel interval has length $4$.
At threshold $z=d$, the entire upper plateau still counts.}
\label{fig:wave}
\end{figure}

\begin{lemma}[First expanded gap]\label{lem:first}
Let $0<q\le n$ and $a\in\R$. If $j$ is the first index for which
$D_q(ah_j)\ge h_j$, then
\begin{equation}\label{eq:first}
                   2\le q/h_j\le 2+256W_j/n .
\end{equation}
\end{lemma}
\begin{proof}
Write $h=h_j$, $d=D_q(ah)$ and $x=q/h$. Since $h\le d\le q/2$,
we have $x\ge2$. Choose $U$ uniformly on the circle and assign
position $i$ the rank of the pair
\[
                  \big(i-D_q(U+ai),-i\big)
\]
in increasing lexicographic order. The second coordinates are
distinct, so these ranks form a permutation $A$. For an earlier gap $b$,
the first coordinate increases by at least $b-D_q(ab)>0$. The
permutation is therefore among those defining $W_j$. At positions
$i$ and $i+kh$, the pair is inverted exactly when
\[
                 D_q(U+ai+akh)-D_q(U+ai)\ \ge\ kh .
\]
The weak inequality uses the decreasing second coordinate. It is
needed because equality can hold on an interval of shifts
(Figure~\ref{fig:wave}).

Let $K=\max(1,\lfloor x/8\rfloor)$. We claim that at least $K/2$
of the integers $1\le k\le K$ satisfy $D_q(kd)\ge kh$. To see
this, put $r=\lceil q/(4d)\rceil$. If $d\ge q/4$, then $r=1$;
otherwise $rd<q/4+d<q/2$. In both cases
$q/4\le rd\le q/2$. Thus every $k\le r$ in range satisfies
$D_q(kd)=kd\ge kh$. A failing $k$ is larger than $r$ and has
$K\ge2$, whence $Kh\le q/8$. If $k-r$ failed as well, the
triangle inequality on the circle would give
\[
  q/4\le D_q(rd)\le D_q(kd)+D_q((k-r)d)<(2k-r)h\le 2Kh\le q/4 .
\]
Translation by $-r$ injects the failures into the successes.

For each successful $k$, we have $D_q(akh)=D_q(kd)\ge kh$ and
$kh\le\max(h,q/8)\le q/2\le n/2$. There are $n-kh\ge n/2$
candidate pairs at that spacing. Each is inverted with probability
$1/2-kh/q$ by Lemma~\ref{lem:wave}, since translating $U$ preserves
its distribution. This probability is at least $(1-2/x)/4$:
when $kh\le h$ it is at least $(1-2/x)/2$, and when $kh\le q/8$
it is at least $3/8$. Finally $K\ge x/16$, since for $x\ge16$,
$\lfloor x/8\rfloor\ge x/16$, and for $x\le16$ the bound follows
from $K\ge1$. Summing over distinct spacings gives
\[
 W_j\ \ge\ \E\,\inv_h(A)
       \ \ge\ \frac K2\,\frac n2\,\frac{1-2/x}{4}
       \ \ge\ \frac n{256}(x-2).
 \qedhere
\]
\end{proof}

\section{Packing at each circumference}\label{sec:packing}

Fix $2g\le q\le n$. By Lemma~\ref{lem:first}, a gap outside the
index set
\[
           J(q)=\{j: 2h_j\le q\le (2+256W_j/n)h_j\}
\]
can never be the first expanded gap at this circumference, whatever
the winding rate. We now show that the remaining gaps suffice to
separate an entire circle of rates.

\begin{proposition}\label{prop:pack}
At every such circumference,
\begin{equation}\label{eq:pack}
                         \frac qg\le\prod_{j\in J(q)}\frac{q}{h_j} .
\end{equation}
\end{proposition}
\begin{proof}
Write $T=q/g\ge2$ and $J=J(q)$. For each label $s\in[0,T)$,
take the following box in $(\R/q\Z)^J$:
\[
                  B_s=\prod_{j\in J}[s h_j,s h_j+h_j)\pmod q .
\]
If $s,t\in[0,T)$ and $D_T(s-t)\ge1$, then
$D_q((s-t)g)=gD_T(s-t)\ge g$. Since $g$ occurs in the list, there
is a first index $j$ with $D_q((s-t)h_j)\ge h_j$. Apply
Lemma~\ref{lem:first} with $a=s-t$ to get $j\in J$. In that
coordinate the two starting points have circular distance at least
$h_j$. The two half-open intervals of length $h_j$ are disjoint:
an intersection would express the difference of their starts modulo
$q$ as the difference of two numbers in $[0,h_j)$, of absolute
value strictly less than $h_j$. Hence $B_s\cap B_t$ is empty.

For a fixed point $y$ in the product, let $E_y=\{s\in[0,T):y\in B_s\}$.
Its labels have pairwise circular distance strictly less than $1$.
We claim $|E_y|\le1$, where bars denote length. If $s_0\in E_y$,
translate the label set by $-s_0$ on the circle of length $T$.
Each resulting label has a representative in $(-1,1)$; it is
unique since $T\ge2$. Split these representatives into the negative
and nonnegative pieces, and add $1$ to the negative piece.
Both pieces then lie in $[0,1)$, with no overlap: overlap would
give two representatives differing by $1$, whose distance on the
$T$-circle is exactly $1$. All the cuts and translations preserve
length. This argument translates the \emph{set of labels}; it does
not require $B_{s+T}=B_s$.

For fixed $s$ the normalized volume of $B_s$ is
$\prod_{j\in J}(h_j/q)$. For fixed $y$ its incident labels have
length at most one. The incidence relation is measurable: in
representatives $y_j\in[0,q)$ each coordinate condition is a finite
union of linear inequalities after cutting at multiples of $q$.
Integrating its indicator in the two orders, with $\mu$ the product
of the uniform probability measures, gives
\[
    T\prod_{j\in J}\frac{h_j}{q}
       =\int_0^T\mu(B_s)\,ds
       =\int |E_y|\,d\mu(y)
       \le1.
 \qedhere
\]
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.48cm,y=.39cm,>=Stealth,font=\small]
 \draw[->] (-.25,0)--(12.8,0) node[right] {$y_1$};
 \draw[->] (0,-.3)--(0,6.5) node[above] {$y_2$};
 \filldraw[fill=black!12,draw=black] (1,1.5) rectangle (3,4.5);
 \filldraw[fill=black!4,draw=black,dashed] (9,1.5) rectangle (11,4.5);
 \draw[black!65,densely dotted] (0,1.5)--(1,1.5) (0,4.5)--(1,4.5);
 \foreach \xx in {1,3,9,11,12}{\draw (\xx,.10)--(\xx,-.10)
                                      node[below] {$\xx$};}
 \node[left] at (0,1.5) {$1.5$};
 \node[left] at (0,4.5) {$4.5$};
 \node at (2,3) {$B_s$};
 \node at (10,3) {$B_t$};
\end{tikzpicture}
\caption{Two coordinates with gaps $2,3$, circumference $12$, and
labels $s=1/2$, $t=9/2$. The second intervals coincide because
$3(t-s)=12$. The first intervals, $[1,3)$ and $[9,11)$, already
separate the boxes. Only the occupied part of the second coordinate
is shown.}
\label{fig:boxes}
\end{figure}

Only one coordinate has to separate a pair of boxes
(Figure~\ref{fig:boxes}). In the language of functions, the
indicator of a box is a tensor product of interval indicators;
disjointness in one coordinate makes the two products orthogonal.
The volume, on the other hand, includes a factor from every
coordinate. On taking logarithms, each interval of circumferences
can therefore be charged separately.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Take logarithms of \eqref{eq:pack} and integrate with respect to
$2\,dq/q$ from $2g$ to $n$. The left side has integral
$\log^2(n/g)-\log^2 2$. The $j$th term on the right is present
only on $[2h_j,(2+256W_j/n)h_j]$. Its integrand is nonnegative
there. Extending from the intersection with $[2g,n]$ to this whole
interval gives an upper bound of
\[
 \int_{2h_j}^{(2+256W_j/n)h_j}2\log(q/h_j)\,\frac{dq}{q}
             =\log^2(2+256W_j/n)-\log^2 2 .
\]
Adding gives the first inequality in \eqref{eq:main}; the intervals
need not be disjoint. For $u\ge2$, the derivative of $\log^2u$ is
$2\log u/u$, whose maximum on that range is $2/e<1$. Its increment
from $2$ to $2+256W_j/n$ is at most $256W_j/n$.
\end{proof}

\section{Producing order at a prescribed gap}\label{sec:pratt}

We prove the matching upper bound in the same model, including the
requirement that \emph{every} pass be complete. The reason two layers
per pass suffice in Pratt's construction is that orders at $2h$ and
$3h$ leave only disjoint adjacent inversions in each $h$-chain.
For the induction on the gaps one also needs persistence of the
orders already produced \cite{Pratt,Poonen}.

\begin{lemma}\label{lem:persist}
Sorting each $h$-chain of a $k$-ordered array preserves $k$-order.
\end{lemma}
\begin{proof}
Write $P_h A$ for the result of sorting the $h$-chains. On arrays
of the same length $P_h$ preserves componentwise inequalities:
in each chain the $r$th smallest value cannot decrease if its
entries increase componentwise. Pad $A$ in two ways, using
sentinels smaller or larger than every key. Its $k$-order says
exactly that
\[
          (\underbrace{-\infty,\ldots,-\infty}_{k},A)
              \ \le\ (A,\underbrace{+\infty,\ldots,+\infty}_{k}).
\]
Apply $P_h$ at length $n+k$. Each sentinel stays at the padded end
of its own chain. The finite keys on the left occur at their original
positions shifted by $k$, which maps each $h$-chain in $A$ onto the
finite part of an $h$-chain in the padded array. Thus the resulting
inequality is the same padded comparison with $A$ replaced by
$P_h A$. It says exactly that $P_h A$ is $k$-ordered.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:optimal}]
For the lower bound, reverse the first $b+1$ keys of the increasing
permutation. The endpoints of this block violate $b$-order, but any
pair whose distance exceeds $b$ is in order. If every gap exceeded
$b$, the network would do nothing to this input. Hence $g\le b$,
and \eqref{eq:resource} and \eqref{eq:main} give
\[
                 S\ge \frac n{256}\big(\log^2(n/b)-\log^2 2\big).
\]
For $n/b\ge4$, the parenthesis is at least $\tfrac34\log^2(n/b)$.
For $2\le n/b<4$, use the decreasing input. Each of its $n-b$
distance-$b$ pairs has to have an endpoint touched by a comparator:
two untouched endpoints would retain their inverted keys. A position
belongs to at most two such pairs, so a comparator touches at most
four. Thus $S\ge(n-b)/4\ge n/8$. Since a layer contains at most
$n/2$ comparators, $\mathrm{dep}\ge2S/n$ gives the depth lower bound in both
ranges.

For the upper bound take the gaps
\[
                 b\,2^u3^v<n,\qquad u,v\in\Z_{\ge0},
\]
in decreasing order. Suppose all earlier passes have sorted their
chains. At gap $h$, the array is $2h$- and $3h$-ordered: these
gaps either occurred earlier, with their orders preserved by
Lemma~\ref{lem:persist}, or are at least $n$, in which case the
orders are vacuous. Every integer $k\ge2$ is a nonnegative sum of
twos and threes. Walking forward by the corresponding multiples of
$h$ shows that every pair $k$ steps apart in an $h$-chain is in
order.

Any inversions left in a chain are adjacent, and two of them cannot
share an endpoint since that would invert a pair two steps apart.
Compare the even-numbered adjacent edges of each chain in one
layer and the odd-numbered edges in a second. Swapping an inverted
adjacent pair changes the relative order of just those two keys.
The other initial inverted pairs are disjoint from it and stay in
their positions until compared; no new inverted pair is created.
The two layers therefore implement $P_h$ on this input. This proves
the induction and gives $b$-order after the last gap $b$.

There are at most $(1+\log(n/b)/\log 2)(1+\log(n/b)/\log 3)$ gaps.
Each uses at most two layers and at most $n$ comparators. Since
$n/b\ge2$, the two upper bounds have the asserted orders with
absolute constants.
\end{proof}

\begin{corollary}[Number of gaps]\label{cor:distinct}
Suppose $2g\le n$. Let $p$ be the number of indices with $W_j>0$
in a nonempty list of gaps used by a complete-pass network of
size $S$. Then $p\ge1$ and
\[
               S\ge\frac{np}{256}\left((n/g)^{1/\sqrt p}-e\right).
\]
In particular, any family of such sorting networks of size
$O(n\log^2 n)$ uses $\Omega(\log^2 n)$ distinct gaps.
\end{corollary}
\begin{proof}
The decreasing permutation has an $h_1$-inversion since $h_1<n$,
so $W_1>0$. An occurrence after the first of any given gap has
$W_j=0$. In \eqref{eq:main}, drop the zero summands. Replacing
$2$ by $e$ inside the remaining logarithms and rearranging gives
\[
        \log^2(n/g)+(p-1)\log^2 2
             \le\sum_{j:W_j>0}\log^2(e+256W_j/n).
\]
The function $u\mapsto\log^2 u$ has second derivative
$2(1-\log u)/u^2\le0$ on $[e,\infty)$. Applying Jensen's
inequality and then using $\sum_jW_j\le S$ bounds the right side
by $p\log^2(e+256S/(np))$. Both logarithms are positive, so taking
square roots and exponentiating gives the stated inequality.

A sorting network has $g=1$ by the block reversal with $b=1$.
If $z=(\log n)/\sqrt p$, the size ratio $S/(n\log^2 n)$ is at
least $(e^z-e)/(256z^2)$, which tends to infinity with $z$.
A bounded ratio therefore bounds $z$, forcing
$p=\Omega(\log^2 n)$. There are at least $p$ distinct gaps.
\end{proof}

Plaxton and Suel \cite[\S\S3, 5]{PS} obtained the scale
$n\exp(\Omega((\log n)/\sqrt m))$ for network size as a function
of the list length $m$. Corollary~\ref{cor:distinct} counts only
passes with a positive inversion maximum. In particular, adding
redundant occurrences of a gap cannot satisfy the distinct-gap
requirement.

\section{When the comparison schedule depends on the input}

For a network, pass $j$ must contain the same comparators on the
input attaining $W_j$ as on every other input. An insertion sort
pays only for the comparisons it makes on the input it sees.
Already on four keys the sum of the separate maximum numbers
of exchanges exceeds the largest total number of exchanges.

Indeed, take gaps $(3,2,1)$. The first maximum is one. The
$3$-ordered permutation $2413$ attains the second maximum of two,
one inversion in each $2$-chain. At the third pass all pairs
at distance at least two are ordered, so only disjoint adjacent
inversions remain. The only input attaining two is $2143$:
its first two and last two keys must be inverted, and each key of
the first pair must be smaller than each key of the last. This
permutation is both $2$- and $3$-ordered. If the second pass
had produced it by two exchanges, both of its $2$-chains must
have been reversed at the start of that pass, giving $4321$.
That input is not $3$-ordered. Hence no input attains all five
exchanges. Four are attained by
\[
              3412 \ \xrightarrow{3}\ 2413
                   \ \xrightarrow{2}\ 1324
                   \ \xrightarrow{1}\ 1234 .
\]
Thus \eqref{eq:resource} does not turn the separate witnesses into
a lower bound of their sum on one input to an adaptive algorithm.
Whether ordinary Shellsort needs $\Omega(n\log^2 n)$ comparisons
in the worst case for every gap list remains a separate question
\cite[\S11]{Poonen}. If a fixed pass need not finish its chains,
even the implication from $W_j$ to the number of comparators in
that pass is lost.

\section*{AI disclosure}
The author found the initial proof by collaborating with several large language models through a research harness, then refined the argument for this paper.

\end{document}